\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[letterpaper,hmargin=1.06in,vmargin=1.03in,headheight=15pt]{geometry}
\usepackage{fancyhdr,xcolor}
\definecolor{ink}{RGB}{23,60,92}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\newcommand{\papertitle}{Independent sets in large covers of bipartite graphs}
\hypersetup{pdftitle={\papertitle},
 pdfauthor={Yusuke Watanabe},
 pdfsubject={Coefficientwise comparison of independent sets with prescribed fibre sizes}}
\allowdisplaybreaks[2]
\newtheorem*{conjecture}{Conjecture}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}{Proposition}[section]
\newtheorem{lemma}[proposition]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[proposition]{Example}
\numberwithin{equation}{section}
\newcommand{\one}{\mathbf{1}}
\newcommand{\cT}{\mathcal T}
\newcommand{\E}{\mathbb E}
\newcommand{\cA}{\mathcal A}
\newcommand{\cL}{\mathcal L}

\newcommand{\cE}{\mathcal E}
\newcommand{\eps}{\varepsilon}
\newcommand{\mv}{\operatorname{mov}}
\newcommand{\KL}{\operatorname{KL}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\textup{arXiv:#1}}}
\makeatletter
\renewcommand{\maketitle}{%
  \thispagestyle{plain}
  \begin{center}
    {\LARGE\@title\par}
    \ifx\@author\@empty\else\medskip{\large\@author\par}\fi
    \medskip{\@date\par}
  \end{center}}
\makeatother
\title{\bfseries\color{ink}\papertitle}
\author{Yusuke Watanabe}
\date{\small 30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix a finite bipartite graph $G$. Among its $M$-sheeted covers, the
trivial cover maximizes the number of independent sets with any
prescribed number of vertices in each fibre, provided $M$ is sufficiently
large. The threshold is uniform over the covers and the prescriptions,
including those within one unit of a boundary constraint. For every
feasible prescription we characterize equality by triviality over its
positive support. We give a sufficient threshold $B(n)$ with
$\log_2\log_2 B(n)=n^2+O(n\log n)$, where $n$ is the order of $G$.
This also allows the base to grow with $M$. The proof separates
occupations close to an endpoint from the remaining occupations.
On the latter we quantify a loss under rearrangement. For the former
we identify the sign of the first cycle contribution to a logarithm
and preserve that sign under sampling without replacement.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $p_G(x)=\sum_{I}\prod_{v\in I}x_v$ be the multivariate
independence polynomial, summed over the independent sets of $G$.
An $M$-sheeted cover $\widetilde G$ replaces each vertex $v$ by a
fibre $\{v\}\times[M]$, where $[M]=\{1,\ldots,M\}$, and each edge
by a perfect matching between the two fibres. We allow parallel edges
and disconnected covers. Identifying $x_{(v,i)}$ with $x_v$ gives a
polynomial $\Pi_{\widetilde G}(x)$. Its coefficient
of $x^a$ counts independent sets using exactly $a_v$ vertices over
each $v$. For the trivial cover, a union of $M$ copies of $G$, this
polynomial is $p_G(x)^M$. Write $\preceq$ for coefficientwise comparison.

\begin{conjecture}[Watanabe, 2011~\cite{W}]
For every finite bipartite graph $G$, every positive integer $M$
and every $M$-sheeted cover $\widetilde G$ of $G$,
\begin{equation}\label{eq:conj}
           \Pi_{\widetilde G}(x)\preceq p_G(x)^M .
\end{equation}
\end{conjecture}

We prove the conjecture for each fixed $G$ and all sufficiently large
$M$. We also characterize equality for each coefficient.

Each edge $uv$ carries a permutation $\alpha_{uv}$ taking labels at $u$
to labels at $v$, with $\alpha_{vu}=\alpha_{uv}^{-1}$. We suppress the
edge index for parallel edges. Write
$N_\alpha(a)=[x^a]\Pi_{\widetilde G}(x)$ and $N_0(a)=[x^a]p_G(x)^M$.
Call the cover \emph{flat} on a subgraph if independent relabellings
at its vertices make all the edge permutations there identities.
A profile $a\in\{0,\ldots,M\}^{V(G)}$ is \emph{feasible} if
$a_u+a_v\le M$ on every edge. Its positive support induces the graph
$G_a=G[\{v:a_v>0\}]$.

\begin{theorem}\label{thm:main}
For every finite bipartite graph $G$ there is an $M_0(G)$ such that
for every $M\ge M_0(G)$ and every $M$-sheeted cover of $G$,
\eqref{eq:conj} holds. For each feasible $a$,
\[
              N_\alpha(a)=N_0(a)
       \quad\Longleftrightarrow\quad
              \text{the cover is flat on }G_a .
\]
For $n=|V(G)|\ge4$ a sufficient threshold is
\begin{equation}\label{eq:B}
       M_0(G)= B(n):=2^{\,nD_n^{\,n+1}},\qquad D_n=2^{n+15}n^4.
\end{equation}
If the underlying simple graph is a forest, one may take $M_0(G)=1$.
This includes every bipartite graph with at most three vertices.
\end{theorem}

The bound is deliberately generous. For instance $B(8)=2^{2^{318}}$.
Even for a fixed graph, the profile may vary arbitrarily with $M$.
It may have coordinates equal to $1$, saturated edges and edges of
slack $1$ simultaneously. The matchings may also vary with $M$.

\begin{corollary}[Growing bases]\label{cor:growth}
Fix $0<\eta<1$. For all sufficiently large $M$, the comparison and
equality criterion in Theorem~\ref{thm:main} hold simultaneously for
all finite bipartite graphs of order
\[
                    n\le(1-\eta)\sqrt{\log_2\log_2 M}.
\]
\end{corollary}
\begin{proof}
For $n\ge4$,
\[
  \log_2\log_2 B(n)=\log_2 n+(n+1)(n+15+4\log_2 n)
                   =n^2+O(n\log n).
\]
For large $n$ this is at most $n^2/(1-\eta)^2$. The finitely many
smaller orders are covered by increasing the lower bound on $M$.
\end{proof}

\subsection{Context and the difficulty at the boundary}

The conjecture arose in connection with the Bethe approximation
\cite[Conjecture~1, Eq.~(4)]{W}. Complementing the bits on one shore makes the edge
constraints log-supermodular. Ruozzi's theorem
\cite[Theorem~4.1]{R} then gives the comparison at every positive
real vector of activities. Prescribing a nontrivial fibre size destroys
this closure property. Two distinct sets of the prescribed size have
an intersection and union of different sizes. Even an inequality at
all positive activities can conceal a negative coefficient in the
difference, as $(1-x)^2$ illustrates.

At $M=2$, the argument of Csikv\'ari
\cite[proof of Theorem~2.1, Eq.~(2.8)]{C} compares within fibres
of the projection. The bipartite double cover of a bipartite graph
is trivial. On simple bipartite graphs, comparison and rigidity hold
for every $M$ and every feasible profile $a$ for which $G_a$ has
treewidth at most two or is chordal bipartite \cite[Theorem~A]{WR}.
Here we impose no such structural condition.
The case of arbitrary bases and arbitrary sheet counts remains open.

There are two obstacles to extracting a coefficient from a comparison
at positive activities. First, a permutation can move very few
labels. Even a polynomial loss in conditioning on the sizes can
then overwhelm the gain. Second, some sizes may be so close to
$0$ or $M$ that the gain itself tends to zero. The next example
measures how small it can be.

\subsection{A relative bound and its scale}

For a covered simple graph $F$ put $\mv(\sigma)=|\{i:\sigma(i)\ne i\}|$ and
\[
 d_F=\min_{(\rho_v)}\sum_{uv\in E(F)}
         \mv(\rho_v\alpha_{uv}\rho_u^{-1}),
\]
where the minimum is over all vertex relabellings, using one orientation per edge. Write $\mathcal F(a)$ for the
connected components of the graph obtained by repeatedly deleting
isolated vertices and leaves from $G_a$.

\begin{theorem}\label{thm:gap}
Let $G$ be a finite simple bipartite graph. Suppose that each component of its $2$-core
has at most $n$ vertices, where $n\ge4$. If $M\ge B(n)$, then every
feasible profile satisfies
\begin{equation}\label{eq:gap}
 \frac{N_\alpha(a)}{N_0(a)}
 \le \exp\left\{-B(n)^{-7/64}
         \sum_{F\in\mathcal F(a)}\frac{d_F}{M^{|V(F)|}}\right\}.
\end{equation}
\end{theorem}

\begin{example}[An even cycle]\label{ex:cycle}
Let $F=C_n$ with $n$ even, $M\ge2$, and $a_v=1$ throughout.
Let $\sigma$ be the product of the permutations once around the cycle.
Then $d_F=\mv(\sigma)$. Indeed one may concentrate the product on
one edge, and the support size of a product is subadditive.
We recall the cycle calculation from \cite[Proposition~2.4]{WR}.
Each occupied fibre specifies a colour. Consecutive colours must
differ after transport. Writing $J$ for the all-ones matrix and
$P_\sigma$ for the permutation matrix, we obtain
$N_\alpha(a)=\operatorname{tr}((J-\mathrm{Id})^nP_\sigma)$.
The transition $J-\mathrm{Id}$ has eigenvalue $M-1$ on constants
and $-1$ on their orthogonal complement. On the latter space
$P_\sigma$ has trace $M-d_F-1$. Consequently
\[
         1-\frac{N_\alpha(a)}{N_0(a)}
           =\frac{d_F}{(M-1)^n+M-1}.
\]
A single transposition shows that one cannot decrease the exponent
$n$ in a uniform relative loss of order $d_F/M^n$ at even orders.
\end{example}

\subsection{How the proof works}

Consider following a label around a base cycle. If it returns to a
different label, the cover imposes a compatibility condition that
the trivial cover avoids. How can we detect it at fixed sizes?
For vertices whose sizes stay away from the endpoints we superpose
two configurations. A path between two copies of one vertex gives
an event missed by a rearrangement map. The number of disjoint paths
controls the loss. Sections~\ref{sec:tilt} and~\ref{sec:condition}
show how to keep this loss when prescribing all the sizes.

Near an endpoint we record only the less frequent bit at each
vertex. A single occurrence can force a whole connected group of
occurrences. Sections~\ref{sec:log} and~\ref{sec:sign} organize these
groups by taking a formal logarithm. When a discrepancy first needs
several groups together, its essential contribution comes from
traversing a cycle. To return from the logarithm to counts, we
reserve mutually compatible choices and sample the remaining
configurations without replacement. Sections~\ref{sec:sampling}
and~\ref{sec:interp} prove a coefficient estimate that makes this
last step possible.

\section{Separating the sizes and assembling the proof}\label{sec:split}

We first give the reduction to two estimates and deduce both theorems
from them. The estimates are proved in the remaining sections.
All logarithms without a subscript are natural.

\subsection{Inclusion coordinates}

Orient every edge from the left shore to the right shore. Let $X_v$
be the set of occupied labels on the left and of \emph{unoccupied}
labels on the right. Then
\[
  |X_v|=k_v=
  \begin{cases} a_v&\text{on the left},\\ M-a_v&\text{on the right},
  \end{cases}
  \qquad \alpha_{uv}X_u\subseteq X_v\quad(u\to v).
\]
Infeasibility makes both counts zero. For feasible sizes, initial
segments give a solution on the trivial cover.

First suppose $G$ is simple. Delete vertices with $a_v=0$.
An isolated vertex contributes $\binom M{a_v}$ to both counts, and
a leaf $v$ with neighbour $u$ contributes $\binom{M-a_u}{a_v}$
for every choice at $u$. The factors are positive, and the permutation
of a leaf edge can always be removed by relabelling the leaf.
The counts factor over components. Each $F\in\mathcal F(a)$ lies in
a component of the $2$-core of $G$, since no vertex of a subgraph of
minimum degree two can be removed by the deletions defining the core.

Work on one such $F$. Write $f=|V(F)|\le n$ and $d=d_F$. Henceforth
$N_\alpha,N_0$ refer to this component. We have $0<k_v<M$ for every
vertex, since each has a neighbour of positive occupation. We may
assume $d>0$.

\subsection{Choosing a reference profile}

The choice of scale is the only step in which we iterate a bound.
We need a reference profile that separates distinct sizes well, yet
permits small deviations from equalities, including equalities at
the endpoints.

\begin{lemma}\label{lem:scale}
If $M\ge B(n)$, there are $S\ge2^n$ and a vector $\mu$ obtained
by rounding $k/M$ in an order-preserving manner such that distinct
numbers in $\{0,1\}\cup\{\mu_v:v\in F\}$ differ by at least $1/S$.
With the following constants,
\begin{equation}\label{eq:scales}
 \Lambda=S^{32n^3},\qquad T=\Lambda^{2^n},\qquad Y=T^{16n},
 \qquad Y^{64}=S^{D_n},
\end{equation}
we have
\begin{equation}\label{eq:budget}
          Y^{64}\le B(n)\le M,\qquad
          \|k/M-\mu\|_\infty\le nY^{-64}.
\end{equation}
\end{lemma}
\begin{proof}
Set $S_0=2^n$ and $S_{j+1}=S_j^{D_n}$. Sort $0,1$ and the $f$
numbers $k_v/M$. Of the at most $n+1$ consecutive gaps, one is
at least $1/(n+1)>1/S_0$. Thus some interval
$[1/S_{j+1},1/S_j)$, $0\le j\le n$, contains no gap.
Join consecutive entries separated by less than $1/S_{j+1}$.
The gap of length at least $1/(n+1)$ keeps $0$ and $1$ in distinct groups.
Within each resulting group replace the entries by one of them,
using the endpoint if present. The groups have width at most
$n/S_{j+1}$ and are separated by at least $1/S_j$. Take $S=S_j$
and use $S_{n+1}=B(n)$.
\end{proof}

In particular, if at most $l$ gaps lie strictly between $0$ and
$2^{-n}$, the first $l+1$ intervals suffice. This explains the
exponent $n+1$ in \eqref{eq:B}. All subsequent estimates use
$M\ge Y^{64}$ and the rounding error in \eqref{eq:budget}.

\subsection{Two estimates}

Write $B=\{v:0<\mu_v<1\}$ for the middle vertices. The other
vertices have sign $+$ if $\mu_v=0$ and sign $-$ if $\mu_v=1$.
At such a vertex record the \emph{rare} labels, meaning the elements
of $X_v$ for $+$ and of $[M]\setminus X_v$ for $-$. Their sizes
$r_v$ satisfy
\begin{equation}\label{eq:rare}
        r_v\ge1,\qquad R=\sum_{v\notin B}r_v\le n^2Y^{-64}M .
\end{equation}
Along edges of the same sign, a rare label forces a rare label
at the other end in the forward direction for $+$ and in the
reverse direction for $-$. Call this implication propagation.
Between opposite signs two matched rare labels are forbidden.
At a middle neighbour a rare label requires a $1$ for sign $+$
and a $0$ for sign $-$. These are all the constraints involving
rare vertices, by the order of the reference profile.

On each component $B_c$ of the induced middle graph, call the
components of the equal-$\mu$ edges \emph{plateaux}, including
singletons. Choose a spanning tree containing a tree within each
plateau. Relabel to make every tree edge an identity. Let $S_c$
be the union of the supports of the remaining permutations in $B_c$.
Every edge permutation within $B_c$ preserves $S_c$. Put
$b=\sum_c |S_c|$.

Define an auxiliary count $N_*$ by making all edges within $B$
identities and dropping just those requirements from rare labels
that arrive in $S_c$ at $B_c$. Keep all other matchings and sizes.
In particular $N_*=N_\alpha$ when $b=0$.

A \emph{word} of $B_c$ is a legal one-sheet bit assignment on it.
For each $c$ let $\pi_c$ be the maximum entropy distribution on
words with mean $\mu|_{B_c}$. We construct it in
Section~\ref{sec:tilt}. Choose a uniform configuration of the
trivial cover of the middle graph with its specified sizes.
Let $H_{cw}$ count the occurrences of word $w$ in $B_c$.
Given this table, the orders are uniform and independent between
components. For $j=0,*$ let $W_j(r)$ be the conditional expected
number of extensions by the rare labels in model $j$. Thus
\begin{equation}\label{eq:averaging}
           N_*/N_0=\E W_*(r)/\E W_0(r).
\end{equation}
For an empty middle graph there is one empty table. In all cases set
\[
     p=S^{-(2n+1)},\qquad \gamma=T^{-1},\qquad \tau=T^{-3},\qquad \eps=Y^{-6}.
\]
A table is good if $\|H/M-\pi\|_\infty\le\eps$, over all entries.

\begin{proposition}[Middle vertices]\label{prop:middle}
Under \eqref{eq:scales}--\eqref{eq:rare},
\[
 N_\alpha\le e^{-\gamma b} N_*,
       \qquad \Pr(H\text{ is not good})\le n e^{-M/(4Y^{12})}.
\]
\end{proposition}

\begin{proposition}[Rare labels]\label{prop:rare}
On every good table, $W_0(r)\ge1$ and
\[
   e^{-\gamma b} W_*(r)
        \le \left(1-\frac{d}{Y^6 M^f}\right)W_0(r).
\]
\end{proposition}

The distinction between $b>0$ and $b=0$ is essential. In the first
case the middle graph supplies a loss and we must bound the price
of dropping requirements. In the second, all nonflatness must be
detected by rare labels. We will locate a positive term in a
logarithmic expansion and show that it survives the exact size
constraints.

\begin{proof}[Proof of Theorems~\ref{thm:main} and~\ref{thm:gap}
assuming Propositions~\ref{prop:middle} and~\ref{prop:rare}]
For either model and any table,
\[
 W_j(r)\le \prod_{v\notin B}\binom M{r_v}
             \le \exp(2nM\sqrt{R/M}),
\]
by $x\log(e/x)\le2\sqrt x$ on $(0,1]$. The contribution of bad
tables to either expectation is at most
\[
 n\exp\bigl(2nM\sqrt{R/M}-M/(4Y^{12})\bigr)
       \le e^{-M/(8Y^{12})}\le Y^{-8}M^{-n}.
\]
Indeed $R/M\le n^2Y^{-64}$, and
$8\log Y+n\log M\le(n+8)\sqrt M\le M/(8Y^{12})$.
The good tables give $\E W_0(r)\ge1/2$. By \eqref{eq:averaging},
\[
 \frac{N_\alpha}{N_0}
 \le e^{-\gamma b}\frac{\E W_*}{\E W_0}
 \le 1-\frac{d}{Y^6 M^f}+2Y^{-8}M^{-n}
 \le 1-\frac{d}{Y^7M^f},
\]
since $d\ge1$ and $f\le n$. Use $Y^{64}\le B(n)$ and
$1-x\le e^{-x}$, then multiply over $F$. Flat components give
equality by relabelling. This proves both assertions for simple graphs.

For a graph with parallel edges, retain one edge from each bundle.
If the resulting simple graph is a forest, leaf deletion gives
equality for every $M\ge1$, and every retained matching can be
made the identity by relabelling. Restoring the other edges can only
decrease the cover count and leaves the trivial count unchanged.
At equality make the retained edges on the positive support identities. If an extra edge there sends $i$
to $j\ne i$, start with a trivial feasible configuration and permute
all labels together so that the two endpoints occupy $i$ and $j$,
respectively. This is possible because their occupied sets are
nonempty and disjoint. Restoring that edge removes this configuration.
This proves the equality assertion as well.
\end{proof}

\section{A loss on the moving sheets}\label{sec:tilt}

Fix a middle component and suppress $c$ for now. Contract each
plateau, keeping parallel edges. Set aside edges internal to
plateaux. The resulting directed graph is acyclic, since $\mu$
strictly increases on every remaining edge. Call these edges strict.
The chosen tree induces a spanning tree of identities on the
contracted graph.

\subsection{Activities on the contracted graph}

Let $\cA$ be the words of the original component, and $\cA^*$ those
constant on each plateau. The latter are the words of the contracted
graph. Choose one representative in each plateau and use the
subscript $\mathrm{rep}$ for restriction to these coordinates.

\begin{lemma}\label{lem:gibbs}
There are positive activities $\lambda$ on the representatives such that
\[
 P=\sum_{w\in\cA^*}\lambda^{w_{\rm rep}},\qquad
 \pi(w)=\one_{\{w\in\cA^*\}}\lambda^{w_{\rm rep}}/P
\]
give the maximum entropy law with mean $\mu$. Moreover
\begin{equation}\label{eq:activity}
 A=\max_i\{1,\lambda_i,\lambda_i^{-1}\}\le S^{2n},\qquad
 \min_{\pi(w)>0}\pi(w)\ge p,\qquad
 h=\min_i\mu_i(1-\mu_i)\ge1/(2S).
\end{equation}
For every $w\in\cA$ one has
$S^{-4n^2-1}\le\lambda^{w_{\rm rep}}/P\le S^{2n^2}$.
\end{lemma}
\begin{proof}
Every law of mean $\mu$ is supported on $\cA^*$, since the nonnegative
bit difference along an equal-mean edge has mean zero. In the contracted
coordinates the convex hull of the words is given by the box and
edge inequalities. Indeed, thresholding all entries of a point in
this polytope at the same uniform number in $[0,1]$ gives a word
with that mean. The point $\mu_{\rm rep}$ is interior with all
slacks at least $1/S$. Minimize
\[
 \log\sum_{w\in\cA^*}\exp(\theta\cdot w_{\rm rep})
                 -\theta\cdot\mu_{\rm rep}.
\]
An interior ball gives a lower bound proportional to $\|\theta\|$,
so a minimizer exists. Differentiation gives the required means for
$\lambda_i=e^{\theta_i}$. The entropy difference from any competing
law equals its relative entropy with respect to $\pi$.

Choose a maximizing word $x_*$ for $\theta\cdot x$ in contracted
coordinates. Write $\theta=\sum_j t_j\nu_j$ with $t_j\ge0$ and at
most $n$ outward normals to constraints $\nu_j\cdot x\le c_j$ tight
at $x_*$. To see this, the cone generated by the tight normals is
closed, since linear dependences can be eliminated to give a finite
union of cones on independent generators. If $\theta$ lay outside,
the residual from its nearest point in the cone would be a feasible
direction of strict increase at $x_*$. Every slack is $0$ or $1$ on
words. Words with slack $1$ in constraint $j$ have weight at most
$e^{-t_j}$ times the maximum. Thus
\[
        1/S\le c_j-\nu_j\cdot\mu_{\rm rep}\le 2^n e^{-t_j}.
\]
Now $\sum_j t_j\le2n\log S$ bounds both $|\theta_i|$ and the
difference in log weight from the maximum. This gives
\eqref{eq:activity}. For arbitrary representative bits use
$1\le P\le 2^n A^n$.
\end{proof}

\subsection{Fixing one column}

We use an elementary consequence of Ruozzi's sorting inequality
\cite[Theorem~3.8]{R}. A nonnegative function $g$ on a Boolean cube
is log-supermodular if $g(x)g(y)\le g(x\wedge y)g(x\vee y)$.
For an array of bits write $z_i$ for row $i$ after sorting each
column decreasingly. If $g$ is log-supermodular and
$g(x)\le\prod_i f_i(z_i)$ with $f_i$ nonnegative, then
$\sum_x g(x)\le\prod_i\sum_z f_i(z)$.
We include a proof in Appendix~\ref{app:sorting}.

Consider an $s$-sheeted cover of the strict edges, weighted by
$\lambda$ at the contracted vertices. Fix the column $X\in\{0,1\}^s$
of a vertex $v$. Let $F_v(X)$ denote its total weight, and let
$f_v(i)$ be the one-sheet weight with bit $i$ fixed there. Include
the weights at $v$ in both. Then
\begin{equation}\label{eq:pin}
                F_v(X)\le\prod_{\ell=1}^s f_v(X_\ell).
\end{equation}
In fact each inclusion constraint is closed under meet and join, and
the product weights are preserved by sorting. Feasibility gives
ordered column sums on each edge, so the sorted rows are legal.
Apply the sorting inequality to the free columns, with the sorted
fixed column supplying the bit at $v$ in each row. The product on the
right is insensitive to the order of that column.

\subsection{How a strict edge creates a deficit}

In the following lemma the fibre labels agree along the chosen tree.
Put $L=2(n+1)2^n$.

\begin{lemma}\label{lem:strict}
If a strict edge moves $m$ labels, the total weight $Z$ on the
$s$-sheeted strict cover satisfies
\begin{equation}\label{eq:strict}
      Z/P^s\le \exp\left\{-\frac{m}{2L^2}
                          h^L(1+A)^{-2L}\right\}.
\end{equation}
\end{lemma}
\begin{proof}
Take the tail $v$ of the edge as root. For each moved $i$, traverse
that edge and return along the tree, ignoring orientation on the
return. This path $H_i$ joins $(v,i)$ to $(v,j)$ for $j\ne i$.
Let $D_i$ and $U_i$ be the vertices from which the path can be reached
and those reachable from the path, respectively, along directed
edges. Include the path itself in both. Put $W_i=D_i\cup U_i$.

There are at most $2^n$ directed paths from any given lifted vertex,
including the empty path, and likewise to any given vertex. Indeed,
record the subsets of original left and right endpoints of the
strict edges on a path. Within each shore their $\mu$-values
strictly increase. Ordering the two subsets by these values and
pairing entries of equal index recovers every original edge, since
the original graph is simple. This also distinguishes parallel edges
after contraction. A lift is unique given its start or its end.
As $H_i$ has at most $n+1$ vertices, $|W_i|\le L$. Each vertex
belongs to at most $L$ such sets. To count them, reach a vertex
of $H_i$ in either direction, then specify its position on the fixed
base walk. Inverting a product of permutations recovers $i$.
Greedy selection therefore gives at least $m/L^2$ disjoint $W_i$.

For root columns $X$ and $X'$ in two configurations, count the selected
paths for which
\[
 (X_i,X'_i)=(1,0),\quad (X_j,X'_j)=(0,1),\quad
 X_k\ne X'_k\ \text{for all }k\in K_i,
 \qquad K_i=\{k:(v,k)\in W_i\}.
\]
Denote their number by $N(X,X')$. We claim, for
$\delta=(1+A)^{-2L}$, that
\begin{equation}\label{eq:swap}
 F_v(X)F_v(X')\le(1-\delta)^{N(X,X')}
                      F_v(X\wedge X') F_v(X\vee X').
\end{equation}

Superpose two legal configurations. On each connected component of
their disagreement set, the disagreement has constant orientation,
since opposite orientations on adjacent vertices violate one of the
inclusions. Swap the two configurations on every such component
meeting a root copy with orientation $(1,0)$. This preserves weight
and legality and sorts the root bits. Given the original root columns,
the disagreement components identify the swaps, so this is injective.
On each counted path the original endpoints disagreed in opposite
directions. Hence the path cannot consist entirely of disagreements
in the image.

Under the product of the two weighted laws with sorted root columns,
force the first configuration to be zero on $D_i$ and the second to
be one on $U_i$. Downward and upward closure ensure legality for
every legal exterior. All fixed root bits there already have the
prescribed values, by the condition on $K_i$. Conditional on all
other bits this event has probability at least $\delta$, since
dropping the constraints on the free bits only increases the
normalizing sum and each specified bit has unconstrained probability
at least $(1+A)^{-1}$. It makes every vertex of the path disagree.
Disjointness of the $W_i$ allows the same lower bound conditional
on the failure of earlier events. This proves \eqref{eq:swap}.

Apply \eqref{eq:pin} on the right of \eqref{eq:swap} and sum over
$X,X'$. Sorting the root bits preserves the product of one-sheet
weights. Thus $(Z/P^s)^2$ is bounded above by the expectation of
$(1-\delta)^{N(X,X')}$ for two independent columns of independent
Bernoulli bits of mean $\mu_v$. A selected path is counted with
probability
\[
  [\mu_v(1-\mu_v)]^2[2\mu_v(1-\mu_v)]^{|K_i|-2}\ge h^L.
\]
These events are independent because their root sets are disjoint.
Taking a square root gives \eqref{eq:strict}.
\end{proof}

\subsection{Allowing a plateau to split}

Return to the original component on the $s=|S_c|$ moving sheets.
For its size vector $u$ set
\[
       \Delta(u)=\sum_{i\to j\ \text{in the plateau trees}}(u_j-u_i).
\]
On a single legal word this lies between $0$ and $n$ and vanishes
precisely on $\cA^*$. For a configuration $y$ on the moving sheets
let $u(y)$ be its size vector.

\begin{lemma}\label{lem:weighted}
Summing over the configurations legal within this lifted component,
\[
       \sum_y \lambda^{u(y)_{\rm rep}}\tau^{\Delta(u(y))}
                      \le P^s e^{-2\gamma s}.
\]
\end{lemma}
\begin{proof}
Suppose $s>0$. Some edge moves at least $s/n^2$ labels.
If the edge is strict, use as a comparison system the contracted cover
of the strict edges alone. If it lies within a plateau, retain besides
the strict edges a collection of disjoint directed pairs from its
permutation, imposing the single inequality $x_\ell\le x_{\sigma(\ell)}$
on each pair at the contracted vertex. Each cycle of length $j\ge2$
supplies $\lfloor j/2\rfloor\ge j/3$ such pairs. This keeps at least
$s/(3n^2)$ inequalities. Only the directed inequality is justified
locally when other sheets of the cycle split.

In the second case, \eqref{eq:pin} with that vertex as root bounds
the weight divided by $P^s$ by the probability of the inequalities
for independent root bits, at most $(1-h)^{s/(3n^2)}$.
In the first case apply Lemma~\ref{lem:strict}. In either case
the comparison system has weight at most $P^s e^{-4\gamma s}$, since
\[
 \min\left\{\frac{h^L(1+A)^{-2L}}{2n^2L^2},\frac{h}{3n^2}\right\}
                \ge S^{-8nL}\ge 4/T
\]
by \eqref{eq:activity}, $L\le4n2^n$ and $2n^2L^2\le S^{2L}$.

Let $J$ be the sheets on which at least one plateau splits in $y$.
Since the plateau trees are aligned, $\Delta(u(y))\ge|J|$.
Read the representative bits. Constraints with both ends outside
$J$ hold in the comparison system. Set to one every representative
on $J$ and every vertex reachable from them along directed edges.
The resulting configuration is legal. At most $L|J|$ bits are
marked for change. Indeed, a strict path may use one additional
directed pair at the distinguished plateau. The location is determined
by the plateau, and one bit records whether the extra step is taken.
Thus at most $2\cdot2^n$ paths start at each of at most $n|J|$
marked representatives.

Given $J$, the set marked for change is predetermined. Restoring
the old bits there and the remaining original bits on $J$ costs,
including the weight ratio, at most
$(2^{L+n} A^L)^{|J|}\le T^{|J|}$. Summing over $J$ multiplies
the comparison bound by at most $(1+T\tau)^s\le e^{s/T^2}$.
This proves the claim, including the empty case by inspection.
\end{proof}

\section{Conditioning on the exact sizes}\label{sec:condition}

Consider $m$ ordinary words on one middle component, uniformly
distributed subject to a feasible sum $q$. Denote this law by
$\Pr_q$ and the empirical frequency vector by $\widehat\pi$.
We will apply the next estimate after some of the stationary sheets
have been read. It is important that the cost in \eqref{eq:prefix}
depends on the length of the specified block.

\begin{lemma}\label{lem:prefix}
Suppose
\begin{equation}\label{eq:mean}
              m\ge Y^{60},\qquad \|q/m-\mu\|_\infty\le Y^{-60}.
\end{equation}
Then
\begin{align}
 \Pr_q(\|\widehat\pi-\pi\|_\infty>\eps)
                       &\le e^{-\eps^2 m/4},\label{eq:conc}\\
 \Pr_q(\text{first $s$ words equal a specified list of sum $u$})
                       &\le e^{\gamma s}P^{-s}
                         \lambda^{u_{\rm rep}}\tau^{\Delta(u)}
                       \qquad (0\le s\le m).\label{eq:prefix}
\end{align}
\end{lemma}

\begin{proof}
Allow every legal word by introducing a second penalty, smaller than
$\tau$. Put $\xi=Y^{-24}$, $\kappa=Y^{-20}$ and $\theta=Y^{-16}$.
Define
\[
  \omega(w)=\lambda^{w_{\rm rep}}\xi^{\Delta(w)}/P_\xi,\qquad
  V(w)=\lambda^{w_{\rm rep}}\tau^{\Delta(w)}/P ,
\]
where $P_\xi$ normalizes $\omega$. The function $V$ dominates both
one-word laws $\omega$ and $\pi$. By Lemma~\ref{lem:gibbs},
$|\cA|\le2^n$ and $\Delta(w)\le n$,
\begin{equation}\label{eq:aux}
 \begin{gathered}
 1\le P_\xi/P\le1+Y^{-23},\qquad
 \min_w\omega(w)\ge Y^{-26n},\\
 V(w)\ge\max\{\pi(w),\omega(w),Y^{-1}\}.
 \end{gathered}
\end{equation}
For the last lower bound use $S^{-4n^2-1}T^{-3n}\ge Y^{-1}$.
Conditioned on the sum, the product law of $m$ copies of $\omega$
is uniform, since both exponents in its weight are linear in the sum.

\paragraph{The cost of the sum.}
We claim that
\begin{equation}\label{eq:sum}
               \Pr_{\omega^{\otimes m}}(\text{sum }q)\ge e^{-\kappa m}.
\end{equation}
Write $a'=2S\|q/m-\mu\|_\infty$. For $a'>0$ the point
$\mu+(q/m-\mu)/a'$ satisfies the box and edge inequalities.
Equalities at $\mu$ persist as weak inequalities by feasibility
of $q$, and the other constraints have slack at least $1/S$.
Common thresholding as in Lemma~\ref{lem:gibbs} expresses this point
as a mean of legal words. Mix that law into $\pi$ in proportion $a'$
to obtain mean $q/m$. If $a'=0$ take $\pi$ itself.

Round the resulting expected word counts down. The unfilled slots,
at most $2^n$ of them, have an integral residual size vector given
by the fractional parts. It satisfies all inclusions and lies
between zero and the number of slots in each coordinate.
Fill them by initial segments. The resulting empirical distribution
$\nu$ has the exact sum and
\[
           \|\nu-\pi\|_\infty\le 2SY^{-60}+2^n/m\le Y^{-58}.
\]
Since $|x\log x-y\log y|\le3\sqrt{|x-y|}$ on $[0,1]$,
with $0\log0=0$, \eqref{eq:aux} gives
\[
 \KL(\nu\|\omega)
 \le \log(P_\xi/P)
       +2^n\bigl(3Y^{-29}+26nY^{-58}\log Y\bigr)\le\kappa/2.
\]
Here $\log(P_\xi/P)=\KL(\pi\|\omega)$.
The table $m\nu$ is a mode of the multinomial law with probabilities
$\nu$. From any positive-probability table, moving one occurrence
from an excess to a deficit relative to $m\nu$ cannot decrease
its probability. Thus this table has probability at least
$(m+1)^{-2^n}$. Changing the law to $\omega$ multiplies this by
$\exp(-m\KL(\nu\|\omega))$. Now
$2^n\log(m+1)/m\le2^{n+1}/\sqrt m\le\kappa/2$, proving \eqref{eq:sum}.

\paragraph{A long list.}
If $s\ge\theta m$, divide the unconditioned probability of the list
by the lower bound \eqref{eq:sum}. Use $\omega\le V$ and
$\kappa m\le\gamma s$. The product of the $V$-weights is
$P^{-s}\lambda^{u_{\rm rep}}\tau^{\Delta(u)}$, which proves
\eqref{eq:prefix} in this range.

\paragraph{A short list.}
By \eqref{eq:aux}, $\|\omega-\pi\|_\infty\le Y^{-23}\le\eps/2$.
For each word the log moment generating function of its centred
indicator is at most $t^2/8$, since its second derivative is a
Bernoulli variance. With $t=\pm2\eps$, a union bound over words and
division by \eqref{eq:sum} give
\[
  \Pr_q(\|\widehat\pi-\pi\|_\infty>\eps)
    \le 2^{n+1}\exp(-\eps^2m/2+\kappa m)\le e^{-\eps^2 m/4}.
\]
This proves \eqref{eq:conc}. For $1\le s<\theta m$, condition on
any table outside this exceptional event. At each step, sampling
without replacement gives probability at most
\[
       \frac{\pi(w)+\eps}{1-\theta}
          \le\frac{1+Y\eps}{1-\theta}V(w)\le e^{\gamma/2}V(w)
\]
for the required next word. Multiply along the list. Since
$\theta\log Y\le\eps^2/8$ and $m\ge Y^{60}$, the exceptional
probability is at most $(\gamma/2)Y^{-s}$. This fits in the
remaining allowance by \eqref{eq:aux} and
$e^{\gamma s}-e^{\gamma s/2}\ge\gamma/2$. The empty list has
probability one.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:middle}]
For the table bound take $m=M$ and sum \eqref{eq:conc} over components.
For the count, fix a choice of rare labels obeying their mutual
constraints and drop all their requirements arriving on moving sheets.
This enlarges the covered count. On each component fix the entire
word at every stationary sheet still read by these labels. All its
internal matchings there are trivial. At most $nR$ words have been
fixed. For the remaining $m$ sheets the required sum $q$ satisfies
\[
 m\ge M-nR,\qquad
 \|q/m-\mu\|_\infty\le
     \frac{nY^{-64}+nR/M}{1-nR/M}\le Y^{-60}.
\]
If the sum is infeasible in the ordinary model, it is infeasible
on the cover as well, since inclusion along a matching implies
the corresponding size inequality.

For a fixed configuration $y$ on the moving $s$ sheets, the vector
$u(y)$ satisfies all size inequalities and can be realized by an
ordinary list of $s$ words, using initial segments. The number of
ways to fill the remaining stationary sheets is unchanged if we
replace $y$ by this particular list. Dividing by the number of
ordinary fillings of all $m$ sheets therefore gives exactly the
probability of \emph{one} specified list. Apply \eqref{eq:prefix},
then sum over $y$ by Lemma~\ref{lem:weighted}. The factor is at most
$e^{\gamma s}e^{-2\gamma s}=e^{-\gamma s}$. Multiply over the
components and sum over the choices fixed at the start. The ordinary
fillings in this comparison count precisely $N_*$. If $B$ is empty
the two claims are immediate.
\end{proof}

\section{A logarithm for the rare labels}\label{sec:log}

We turn to Proposition~\ref{prop:rare}. The order of two operations
will matter. A formal logarithm detects which interactions can see a
nontrivial permutation. Sampling words from the actual frequency
tables must be applied to the full generating function. It is a
linear operation and need not respect products.

\subsection{Recording the reads}

Work with identity matchings inside $B$. In addition to models $0$
and $*$, use model $\mathrm{full}$ with the original matchings incident to
the rare vertices and \emph{all} their requirements retained.
For a choice of rare labels satisfying propagation and the prohibitions,
put a variable $x_v$ at each selected position above $v$. A position
in a middle component is a pair $(c,j)$ consisting of the component
and a sheet label. Whenever that position is read, multiply by
\begin{equation}\label{eq:read}
           \sum_{\substack{w\in\cA_c\\
                    w\ \text{satisfies all requirements at }(c,j)}} X_{cw}.
\end{equation}
Use this factor once per distinct position, combining all its
requirements. Here $X_{cw}$ are new indeterminates for words.
Sum the products to get $Z_0(x;X),Z_*(x;X),Z_{\mathrm{full}}(x;X)$, each with
constant term $1$ in $x$. Substitution of $\pi$ for $X$ uses
independent words at distinct positions.

For a table $H$ define the linear functional
\begin{equation}\label{eq:sample}
  \cL_H(X^\beta)
   =\prod_c\frac{\prod_w(H_{cw})_{\beta_{cw}}}{(M)_{|\beta|_c}},
  \qquad |\beta|_c=\sum_w\beta_{cw},
  \qquad (a)_i=a(a-1)\cdots(a-i+1).
\end{equation}
The empty product is one. The ratio is the probability of specified words
at distinct positions in each component. For $j=0,*$ and sizes $s$,
\[
                  W_j(s)=[x^s]\cL_H Z_j.
\]
We use this notation also at smaller sizes, always with the same
middle table. Negative indices give zero. We only extract through
the degrees required, where all falling factorial denominators
are positive.

\subsection{Types and their permutations}

A \emph{type} $i$ is a nonempty connected set of rare vertices of
one sign, closed under propagation. Write $u_i$ for its indicator
vector. A nonempty set $I$ of types is admissible if the types of
each sign are pairwise disjoint and nonadjacent. Opposite signs
may be adjacent. Both the number of types and the number of
admissible sets are at most $2^n$, since in the latter case the
union determines its same-sign connected components. Write
$u_I=\sum_{i\in I}u_i$.

Every exponent $s$ in $Z_j$ satisfies the size inequalities of
propagation. These inequalities are closed under addition and
therefore hold also in $\log Z_j$. At each positive height $l$,
split $\{v:s_v\ge l\}$ into connected components of each sign.
The resulting types have multiplicities $\nu_i(s)$ satisfying
\[
           s=\sum_i\nu_i(s)u_i,\qquad |\nu(s)|\le |s|\le n|\nu(s)|,
\]
where $|\cdot|$ on nonnegative multi-indices denotes the sum of the
coordinates. In particular $s\mapsto\nu(s)$ is injective.
The types at height one form the first layer $I(s)$.

Introduce formal variables $z_i$ for the types, with $z_I=\prod_{i\in I}z_i$.
Define $D(z;X)$ by replacing each monomial $x^s$ in
$\log Z_0-\log Z_*$ by $z^{\nu(s)}$, then adding $Kb\sum_i z_i$,
where $K=S^{12n^3}$. This replacement is linear. The substitution
$z_i=x^{u_i}$ recovers the identity
\begin{equation}\label{eq:restore}
        Z_*\exp D((x^{u_i});X)
                 =Z_0\exp\left(Kb\sum_i x^{u_i}\right).
\end{equation}
The correction will pay for ignoring requirements in model $*$.

For an admissible $I$, retain the vertices in its union, their
induced edges, and all edges from them to the middle graph.
Collapse each middle component to one vertex, omitting its internal
edges. Keep the original matching on each incident edge and remember
which bit it reads. Let $d(I)$ be the minimum total number of moved
labels on this multigraph under vertex relabellings, using all
connections, even ignored ones. Set $d(\varnothing)=0$ and
$g_I=d(I)+b$ for $I\ne\varnothing$. Then
\begin{equation}\label{eq:monotone}
        d(A)\le d(I)\quad(A\subseteq I),\qquad g_I\le 2n^2M.
\end{equation}
Each term of $D$ indexed by $s$ depends only on the constraints on
its support, since one can set all the other $x$-variables to zero.
The number of labels moved around a closed walk is at most the
sum of the movements of the edges traversed, with multiplicity.
We use this in any labelling, since a change of labels conjugates
the product around the walk.

Write $\cE=\sum_i z_i\partial_{z_i}$. Norms of polynomial
coefficients below are sums of absolute coefficients in $X$.

\begin{lemma}[Leading terms]\label{lem:lead}
For $h\ge1$ and each first layer $I$, the sum over indices $\nu$
of degree $h$ with that layer satisfies
\begin{equation}\label{eq:lognorm}
 \sum_\nu\big(\|[z^\nu]D\|_1+\|[z^\nu]\cE D\|_1\big)
    \le \Lambda^h g_I,\qquad
              \deg_X [z^\nu]D\le n^2h.
\end{equation}
The first squarefree coefficient with this layer satisfies
\begin{equation}\label{eq:leadsign}
 [z_I]\cE D(z;\pi)
 \ \ge\ \Lambda^{-1}g_I-
             \Lambda\sum_{\varnothing\ne A\subsetneq I}g_A .
\end{equation}
\end{lemma}

We prove the norm estimate now and the sign estimate in
Section~\ref{sec:sign}. A loss indexed by a proper subset in
\eqref{eq:leadsign} will be assigned to a higher-order term after
factoring out that subset.

\subsection{Deleting one position}\label{sec:deletion}

Join two rare positions if they interact by propagation or prohibition,
or if they can read the same middle position. This auxiliary graph
has maximum degree $\delta_0\le n+n^3$, since each position makes
at most $n$ reads and at most $n^2$ rare positions can read one
middle position. The weight of a selection factors over its connected
components in this graph. In particular any missing target of a
propagation can be detected by testing the component of its source.

For a set $U$ of available positions let $Z_U$ be the generating
function when all positions outside $U$ are unselected. Denote by
$w(A)$ the weight of selecting precisely $A$, zero for an illegal
selection. For $v\in U$, splitting according to the component of
$v$ gives
\begin{equation}\label{eq:delete}
 \frac{Z_U}{Z_{U\setminus\{v\}}}
 =1+\sum_{\substack{A\subseteq U\text{ connected}\\v\in A}}
       w(A)\frac{Z_{U\setminus N[A]}}{Z_{U\setminus\{v\}}},
\end{equation}
where $N[A]$ is the closed neighbourhood.
Give each $x$-variable weight $\rho_0=S^{-8n^2}$ and each $X$-variable
weight one in the absolute coefficient sum. A connected set of size
$l$ has weight of norm at most $(2^{n^2}\rho_0)^l$.
At most $(1+\delta_0)^{2l}$ such sets contain $v$, by recording a
walk around a spanning tree.

By induction on $|U|$ the ratio on the left differs from one by
norm at most $1/2$. Indeed each ratio in the sum is a product of
at most $(1+\delta_0)l$ inverse ratios for smaller sets, of norm
at most two each. The geometric ratio
\[
       (1+\delta_0)^2 2^{n^2}2^{1+\delta_0}\rho_0\le1/3
\]
closes the induction. The logarithm of a one-position ratio thus
has norm at most one. This argument also works with all series
truncated at any fixed $x$-degree.

If two systems differ on $w$ individual matched pairs or ignored
reads, exclude the affected rare endpoints in both systems. For
a changed image one can exclude the source and both targets, and for
a dropped read just the source. The remaining polynomials coincide.
The change of the logarithm in degree $l$ has unweighted norm at most
$8w\rho_0^{-l}$ by successive deletions in the two systems.

For the coefficient of $x^s$ we can forbid selection off its support.
Propagation closure leaves precisely the constraints used to define
$d(I(s))$. Relabel to attain that minimum. A common relabelling at
a middle component preserves the grouping of reads in \eqref{eq:read}.
There are at most $n^2 b$ ignored reads. The uncorrected coefficient
difference is therefore bounded by
$8n^2 S^{8n^3h}g_I$ for $|\nu(s)|=h$. At most $2^{nh}$ monomials
occur in this degree. Multiplying by $1+h$, and including the
linear correction with $K=S^{12n^3}$, gives \eqref{eq:lognorm}
by $\Lambda=S^{32n^3}$. The degree bound follows from at most
$n$ reads per selected position. This proves the first part of
Lemma~\ref{lem:lead}.

\section{The sign of the first cycle contribution}\label{sec:sign}

We prove \eqref{eq:leadsign}. First compare $Z_0$ and $Z_{\mathrm{full}}$, so
all requirements are present. Throughout this section probabilities
of separate middle positions refer to independent words with laws
$\pi_c$.

\subsection{One word and one type}

Consider two events on a single middle word. Each requires a
nonempty set of bits to be all one or all zero. Their covariance
is at least $p^2$ for equal directions and at most $-p^2$ for
opposite directions. Here is a direct proof. On the connected
contracted component take two independent words $U,V$ and condition
on the unordered pair of bits at each vertex. The orientation of
the disagreement is constant on each disagreement component.
The orientations are independent fair choices, since swapping on
any such component preserves legality and the product of weights.
For an all-one event with indicator $f$, the difference $f(U)-f(V)$
is increasing in these choices, ordered towards $U=1$. For an
all-zero event it is decreasing. These differences have conditional
mean zero. The sign of their conditional covariance follows by
conditioning successively on the independent binary choices
(the one-bit assertion is the product of the two increments divided
by four). When all bits disagree there is just one component.
The two orders of the all-zero and all-one words contribute at least
$2p^2$ in absolute value. The unconditional expectation of the
product of differences equals twice the covariance, as claimed.

The monomial $x^{u_i}$ of one type cannot split into two nonempty
monomials in the logarithm. A partition of a connected type into
two propagation-closed sets would cut a propagation edge. Thus the
logarithmic coefficient equals the original coefficient here.
Align an internal spanning tree of the type and one read into
each middle component it meets. A root label now determines all
rare positions in the type. If any remaining edge moves this
label, either an internal inclusion fails or a group of reads that
would be made in one position splits across several positions.
All requirements have the same direction. Merging their groups
one pair at a time cannot decrease the probability. A strict merge
gains at least $p^2$, multiplied by the remaining group probabilities,
each at least $p$ by a constant word. Rejection or splitting
therefore loses at least $p^{n^2+2}$ per affected label. There are
at least $d(\{i\})/n^2$ such labels. Restoring the ignored reads
changes the coefficient by at most $8n^2S^{8n^3}b$ by
Section~\ref{sec:deletion}. The term $Kb$ covers this error and
gives \eqref{eq:leadsign} for one type.

\subsection{Reducing several types to relative permutations}

Fix $|I|\ge2$ and put $E_I=\sum_{\varnothing\ne A\subsetneq I}d(A)$.
We track the cost of changing a permutation by the number of arguments
on which it changes. Such a change alters the minimum total movement
by at most its cost, by the triangle inequality in either direction.

Align a tree within each type, correct its other internal matchings
to identities, and make all reads from that type to a given middle
component use one matching. For each correction the cost is the
movement on a fundamental cycle in that one type with its middle
neighbours, hence at most $d(\{i\})$ for type $i$. This follows by
viewing the cycle in the minimizing labelling, where each edge is
used once. Only differences between the reads are corrected, so
different types need no conflicting relabellings of a middle component.
Total cost is at most $n^2 E_I$.

Now represent each type by its root label. Make one factor for each
middle component read, and one for each prohibition between types.
A type sends its root label to each incident factor by its matching.
At a middle factor use a single word for equal arriving labels and
independent words for distinct labels. At a prohibition factor use
the identity at one end and the edge permutation at the other,
and assign weight zero to coincident labels. This describes the
coefficient of $x^{u_A}$ for each $A\subseteq I$ by summation over
one root label per type in $A$, using just the incident demands
from these types. In the expansion of the logarithm, every partition
of the monomial is a partition of whole types, by the same
propagation argument as before. More explicitly, if $m_A$ is
the coefficient for $A$ in the model under consideration, then
\begin{equation}\label{eq:partition}
 [x^{u_I}]\log Z=\sum_{\mathcal P}
     (-1)^{|\mathcal P|-1}(|\mathcal P|-1)!
                  \prod_{A\in\mathcal P}m_A ,
\end{equation}
summing over set partitions of $I$. Indeed the $j$th term of the
logarithm orders the $j$ blocks in $j!$ ways with multiplier
$(-1)^{j-1}/j$. The term with one block is $m_I$.

Let $w_i$ be the product of single-type probabilities at the
factors incident to $i$. For a factor shared by two types, with
just these types present, let $v_f$ be the weight at equal arriving
labels divided by the product of the individual weights. It is zero
at a prohibition. Distinct labels give ratio one. The covariance
calculation gives
\begin{equation}\label{eq:ratios}
 \prod_{i\in I}w_i\ge p^{n^2},\qquad
 \begin{cases}
       v_f\ge1+p^2 &\text{for equal signs},\\
       0\le v_f\le1-p^2 &\text{for opposite signs}.
 \end{cases}
\end{equation}
A nonempty product of ratios for a fixed pair satisfies the same
alternative. A shared factor specifies a relative permutation
$\sigma_f$ taking the first root label to the unique second label
giving coincidence.

\subsection{Two types}

For a fixed first label $j$, group the shared factors by the value
of $\sigma_f(j)$, and denote the products within the groups by $v_a$.
When the second label is summed, the ordinary count minus the
covered count, divided by $w_1 w_2$, is
\begin{equation}\label{eq:pair}
              \prod_a v_a - 1-\sum_a(v_a-1).
\end{equation}
This follows by comparing $M-1+\prod_a v_a$ with
$M+\sum_a(v_a-1)$. The singleton contributions agree, so the same
difference applies in the logarithm after summing over $j$.
Every merge of two groups contributes $(v_a-1)(v_b-1)$, which is
at least $p^4$ by \eqref{eq:ratios}. Let $t$ be the number of first
labels giving at least two groups. The gain is at least
$t p^{n^2+4}$. Aligning every relative permutation with one chosen
permutation costs at most $n^2 t$ and makes the system flat.
With no shared factor take $t=0$, as the system is already flat.

\subsection{Three or more types}

Join two types in a simple graph $H_I$ if they share a factor.
For each adjacent pair choose one relative permutation, using its
inverse for the reverse direction. We spell out why only a cycle
passing through all the types can contribute beyond errors controlled
by $E_I$.

After the initial corrections the minimum movement on each proper
subset is at most $(1+n^2)E_I$. The discrepancy between two relative
permutations for a pair and the movement around any simple cycle
omitting a type are both at most
\[
                            C_1=16n^5 E_I .
\]
Indeed each is measured by a closed walk in a proper subset, of
length at most $2n(n+2)$ on inserting the paths inside types and
through factors. Bound each traversal by the total movement in a
minimizing labelling of that subset. A cycle through all types with
a chord splits into two shorter cycles, so its movement is at most
$2C_1$. For a triangle with a factor common to all three vertices,
using that factor on every side makes the product an identity, at
a discrepancy of at most $3C_1$.

Except when $H_I$ itself is a simple cycle and each factor meets at
most two types, this controls every fundamental cycle. Indeed an
extra edge on a spanning cycle is a chord, and three vertices meeting
one factor form a triangle. Align a spanning forest of $H_I$.
The selected relative permutations then move at most $3C_1$ labels
each, and any other ones at most $4C_1$. Align one incidence at
each middle factor by relabelling the factor, and correct the
others, treating each prohibition directly. This flattens the
system at additional cost at most $4n^2 C_1$ including all repeated
reads. In this case put $t=0$.

In the exceptional case align all relative permutations on each
adjacent pair with the one chosen, at additional cost at most $n^2 C_1$.
This can be done separately on each pair because no factor meets
three types. Write $v_e$ for the product of the ratios on a pair
$e$ and $t$ for the movement of the product around the cycle.
Aligning all but the last pair shows that flattening would cost
at most $n^2 t$ more. We compute the coefficient \emph{before} this
last change. It has logarithmic difference exactly
\begin{equation}\label{eq:cycle}
                  t\prod_{i\in I}w_i\prod_{e\in H_I}(v_e-1).
\end{equation}
In fact every proper subset gives a forest of pair interactions
and its sum agrees with the trivial sum after relabelling. Hence
all terms with two or more blocks in \eqref{eq:partition} cancel. In the full moment,
expand each pair weight relative to independence as
$1+(v_e-1)\one_{\{\text{coincidence on }e\}}$. Every proper edge
subset is again a forest and has equally many assignments in the two
models. Taking every edge allows $M$ choices of starting label in
the ordinary model, and $M-t$ in the other. This proves
\eqref{eq:cycle}. The number of changes of sign around the cycle
is even. Thus the product is positive and the difference
is at least $t p^{n^2+2n}$.

\subsection{Accounting for the corrections}

Put $P_0=(10n)^{12}$. In all cases with $|I|\ge2$ we spent at most
$P_0 E_I$ to reach the system in which the difference was computed,
and $d(I)\le P_0(E_I+t)$, since $n^2 E_I+4n^2 C_1\le P_0 E_I$.
The logarithmic difference on returning to the original matchings
and dropping the specified reads is therefore at least
\[
    t p^{n^2+2n}-8 S^{8n^3}(P_0E_I+n^2 b)
\]
by Section~\ref{sec:deletion}. The Euler derivative multiplies
this coefficient by $|I|$. Since
\[
 \frac{p^{n^2+2n}}{P_0}\ge\frac{2}{\Lambda},\qquad
 n(1+8S^{8n^3})(P_0+n^2)\le\Lambda/2,\qquad
 \sum_{\varnothing\ne A\subsetneq I}g_A\ge E_I+b,
\]
we obtain \eqref{eq:leadsign}, completing Lemma~\ref{lem:lead}.

\begin{corollary}\label{cor:factor}
There is an identity of formal series
\begin{equation}\label{eq:factor}
 \cE D=\sum_{I:g_I>0} g_I z_I U_I(z;X),\qquad
                    U_I(0;\pi)\ge(2\Lambda)^{-1}.
\end{equation}
In degree $h$ in $z$ the absolute coefficient sum of $U_I$ is
at most $\Lambda^{h+n}+2^{2n+1}\Lambda$ and the $X$-degree is
at most $n^3(h+1)$.
\end{corollary}
\begin{proof}
Every term of first layer $I$ is divisible by $z_I$ and vanishes
if $g_I=0$, by \eqref{eq:lognorm}. If the coefficient of $z_I$
at $\pi$ falls short of $g_I/(2\Lambda)$, add the missing scalar
times $z_I$ and subtract it in a term factored by $g_A z_A$, choosing
a nonempty proper subset with largest $g_A$. By \eqref{eq:leadsign}
the shortfall is at most $2^n\Lambda g_A$, and $g_A\le g_I$.
The subtracted term still contains $z_{I\setminus A}$, so it
changes no constant term. Divide the remaining terms with first
layer $I$ by $g_I z_I$. The bounds follow from \eqref{eq:lognorm}
at degree $h+|I|$ and at most $2^n$ corrections.
\end{proof}

\section{A coefficient estimate for sampling without replacement}
\label{sec:sampling}

The factors in \eqref{eq:factor} are positive at their leading
terms after evaluation at $\pi$. We need positivity after actual
sampling, in the presence of other factors with signed coefficients.
The following lemma is independent of the graph.

Consider boxes $c$ with letter counts $n_{cj}$, totals $N_c\ge M/2$,
and the functional $\cL$ of \eqref{eq:sample} with these counts and
denominators $(N_c)_{|\beta|_c}$. With no boxes use the identity.
Let $z$ be a nonempty finite family of variables and let
\[
 A(z;X)=\sum_{|u|\ge1}A_u(X)z^u,\qquad U(z;X)=\sum_{u\ge0}U_u(X)z^u
\]
have real coefficients, with $\deg_X A_u\le L'|u|$ and
$\deg_X U_u\le L'(|u|+1)$, where $L'\ge1$ is integral. For
$V=\sum v_{u\beta}z^u X^\beta$ use the norm
\[
      \|V\|_\rho=\sum_{u,\beta}|v_{u\beta}|\rho^{|u|}2^{|\beta|}.
\]
Use a subscript $\le l$ in addition to restrict the $z$-degree
to at most $l$. All expressions involving $\cL$ can be truncated
at the degrees used below. Write $e_i$ for the unit multi-index.

\begin{lemma}\label{lem:sampling}
Fix $a,\rho>0$ and an integer cutoff $R\ge0$ for the degree
in $z$. It suffices to retain $A$ through degree $R+1$ and $U$
through degree $R$ in $z$. Suppose, with $a_{u\beta}=[X^\beta] A_u$, that
\begin{equation}\label{eq:hyp}
 \begin{gathered}
 L'(R+1)\le M/4,\qquad
 \sum_{u,\beta} L'|u|\,|a_{u\beta}|\rho^{|u|}2^{|\beta|}\le1/16,\\
 \cL(A_{e_i})\ge a\quad\text{for every }i,\qquad
 B_1=\max_i\|\partial_{z_i}A\|_\rho,\qquad
 \delta=\frac{2R}{a M\rho},\qquad B_1\delta\le a/2 .
 \end{gathered}
\end{equation}
Then $P_\nu=[z^\nu]\cL(e^{MA})>0$ for $|\nu|\le R$, and
\begin{align}
 \nu_i P_\nu &\ge (aM/2)P_{\nu-e_i} \quad(\nu_i>0),\label{eq:lower}\\
 \left|\frac{[z^\nu]\cL(U e^{MA})}{P_\nu}-\cL(U_0)\right|
         &\le\delta\|U\|_\rho .\label{eq:mark}
\end{align}
\end{lemma}

\begin{proof}
Put $P=\cL(e^{MA})$. Its constant term is one, so the following
formal division uses no sign hypothesis on the coefficients of $P$.
Write
\[
          \cT(V)=\frac{\cL(Ve^{MA})}{P},\qquad \cT_\beta=\cT(X^\beta).
\]
For $|\beta|+L'l\le L'(R+1)$ we claim
\begin{equation}\label{eq:T}
                 \|\cT_\beta\|_{\rho,\le l}\le2^{|\beta|}.
\end{equation}
Induct on $l$ and then on $|\beta|$. For $\beta=0$ we have $\cT_0=1$.
If $\beta_{dk}>n_{dk}$ for some letter in some box, every monomial
$z^u X^\kappa$ of $e^{MA}$ with $|u|\le l$ gives a zero factor
$(n_{dk})_{\beta_{dk}+\kappa_{dk}}$ in $\cL(X^{\beta+\kappa})$.
The denominators are nonzero since $|\beta+\kappa|\le M/4$.
Thus $\cT_\beta$ vanishes through degree $l$, as $P(0)=1$.

We may now assume $\beta_{dk}\le n_{dk}$ for all $d,k$ and write
$\beta=\eta+e_{cj}$. Cross-multiplying the one-draw update for
the falling factorials gives
\begin{align}
 (N_c-|\eta|_c)\cT_\beta
  &=(n_{cj}-\eta_{cj})\cT_\eta \notag\\
  &\quad+M\sum_{u,\alpha} a_{u\alpha}z^u
       (|\alpha|_c \cT_{\beta+\alpha}
               -\alpha_{cj}\cT_{\eta+\alpha}).\label{eq:oneletter}
\end{align}
Indeed, apply the update to each monomial of $X^\eta e^{MA}$.
The extra letter counts from the exponential are obtained by
$X_{ck}\partial_{X_{ck}}e^{MA}
=M(X_{ck}\partial_{X_{ck}}A)e^{MA}$. This identity works even if a
specified letter has run out.

For the first term, all remaining letter counts are nonnegative, so
\[
  0\le n_{cj}-\eta_{cj}\le\sum_k(n_{ck}-\eta_{ck})=N_c-|\eta|_c .
\]
Only terms with $1\le |u|\le l$ contribute through degree $l$.
Since $|\alpha|\le L'|u|$, the induction hypothesis applies to
both series through degree $l-|u|$, including the zero cases above.
Using $N_c-|\eta|_c\ge M/4$ in \eqref{eq:oneletter} gives
\[
 \frac{\|\cT_\beta\|_{\rho,\le l}}{2^{|\beta|}}
 \le \frac12+4\sum_{u,\alpha}|a_{u\alpha}|\rho^{|u|}2^{|\alpha|}
       \left(|\alpha|_c+\frac{\alpha_{cj}}2\right)
 \le \frac12+\frac{6}{16}=\frac78 ,
\]
where the last bound follows from \eqref{eq:hyp}. This proves
\eqref{eq:T}. Applying it term by term to $U$ gives
\begin{equation}\label{eq:TV}
      \cT(U)(0)=\cL(U_0),\qquad
             \|\cT(U)\|_{\rho,\le R}\le\|U\|_\rho .
\end{equation}
It applies also to $U=\partial_{z_i}A$.

Next induct on $|\nu|$, starting at $P_0=1$. For $\nu_i>0$ put
$m=\nu-e_i$. Lower degrees in \eqref{eq:lower} give
$0<P_{m-u}\le(\rho\delta)^{|u|}P_m$ for $u\le m$.
Since $B_1\ge a$, we have $\delta\le1/2$. For a scalar series $V$,
\begin{equation}\label{eq:scalar}
  |[z^m] (VP)-V(0)P_m|\le\delta\|V\|_{\rho,\le R}P_m .
\end{equation}
Use $\partial_{z_i}P=M \cT(\partial_{z_i}A)P$ in
\eqref{eq:scalar} and then \eqref{eq:TV}. This yields
$\nu_iP_\nu\ge M(a-\delta B_1)P_m$, closing the induction.
Now \eqref{eq:scalar} applies through degree $R$. Take $m=\nu$
and $V=\cT(U)$ to get \eqref{eq:mark}.
\end{proof}

\section{Returning to the prescribed coefficient}\label{sec:interp}

Fix a good table $H$. We interpolate only the logarithmic difference,
leaving the sampling operation outside the product. For $|s|\le R$
put
\begin{equation}\label{eq:Q}
 Q_s(t)=[x^s]\cL_H
       \left(\left.Z_*(x;X)e^{D(tz;X)}\right|_{z_i=x^{u_i}}\right),
                  \qquad 0\le t\le1 .
\end{equation}
These are polynomials, and $Q_0=1$. We set $Q_s=0$ for a negative
coordinate. By \eqref{eq:restore} the endpoints are
\begin{equation}\label{eq:endpoints}
 Q_s(0)=W_*(s),\qquad
 Q_s(1)=[x^s]\exp\left(Kb\sum_i x^{u_i}\right)
                         \sum_{v} W_0(v)x^v .
\end{equation}

\begin{lemma}\label{lem:diff}
For $|s|\le R$ we have $Q_s\ge0$ on $[0,1]$. For $0<t\le1$,
\begin{align}
 Y^{-1}\sum_I g_I t^{|I|-1}Q_{s-u_I}
   &\le Q_s'\le Y\sum_I g_I t^{|I|-1}Q_{s-u_I},\label{eq:positive}\\
              0&\le t Q_s'\le Y^4|s|Q_s .\label{eq:speed}
\end{align}
The sums are over nonempty admissible $I$ with $g_I>0$.
\end{lemma}

The difficulty is that the exponential in \eqref{eq:Q} has signed
coefficients. We first isolate enough choices inside $Z_*$ to
supply the positive linear terms required by Lemma~\ref{lem:sampling}.

\subsection{Reserving disjoint choices}

A lift of a type consists of one position at each of its vertices
such that all internal edges match those positions. Call a type
of the first kind if $d(\{i\})\le M/2$. It has at least $M/2$
lifts. In a minimizing labelling at least $M/2$ labels are fixed
by all matchings in the graph defining $d(\{i\})$.
Two candidates conflict if they overlap, have adjacent rare
positions or read the same middle position. Reading here can be
tested before dropping any requirements. At most one lift of a given
type passes through a specified position, by connectivity. A lift
has at most $n$ positions and $n^2$ reads. The number of candidates
excluded by it, including itself, is at most
\[
                 2^n\bigl(n(n+1)+n^4\bigr)\le S^6 .
\]
We may reserve $\lfloor M/S^{10}\rfloor$ lifts of each first kind
type, all mutually free of conflicts. Greedy selection excludes
at most $2^n M S^6/S^{10}<M/4$ candidates in total.

Given a selection in $Z_*$, take connected components using only
the propagation edges between selected positions, ignoring their
direction. Remove those components that are reserved lifts. Keep
the other positions and specify one compatible word at every
middle position still read. Denote these data by $E$, of weight
$x^{s_E}X^{\beta_E}$. There is an exact polynomial decomposition
\begin{equation}\label{eq:reserve}
 Z_*=\sum_E x^{s_E}X^{\beta_E}F_E((x^{u_i});X),\qquad
 F_E(z;X)=\prod_\ell(1+z_{i(\ell)}p_\ell(X)).
\end{equation}
Here omit reserved lifts that overlap the retained positions,
join one of their propagation components, violate a prohibition,
or disagree with an already specified word. In $p_\ell$ use
\eqref{eq:read} only for newly read positions. To see the identity,
expand the word choices first. The removal rule is unique, and
reinserting any subset of the allowed lifts creates exactly the
removed kind of components, with no interactions between them.
This also explains why a word already read must not be counted twice.

If $|s_E|\le R$, at most $S^6R$ candidates conflict with the retained
positions or their reads, using the same local count as above.
Consequently each first kind type has at least $M/(2S^{10})$
unaffected candidates left, since $R/M\le n^2Y^{-64}$ and $M\ge Y^{64}$.
For these $p_\ell(\pi)\ge p^{n^2}$, by using constant words of the
required sign. Each $p_\ell$ has $X$-degree at most $n^2$ and
coefficient sum at most $2^{n^3}$.

\subsection{Applying the sampling lemma}\label{sec:applysampling}

Only terms $E$ with $|s_E|\le R$ can contribute to \eqref{eq:Q},
since every further power of $x$ has nonnegative exponents.
For these terms $|\beta_E|\le n|s_E|\le nR$. If any entry of
$\beta_E$ exceeds the corresponding entry of $H$, the term vanishes
under $\cL_H$ even after multiplication by any series in the permitted
degrees. Otherwise put $H'=H-\beta_E$ and use the remaining totals
$N_c=M-|\beta_E|_c$ in the denominators of $\cL_{H'}$.
The falling factorials give
\begin{equation}\label{eq:remove}
   \cL_H(X^{\beta_E}V)=\cL_H(X^{\beta_E})\cL_{H'}(V).
\end{equation}
Every box in $H'$ has size at least $M-nR\ge M/2$. All its
frequencies are within $Y^{-6}+2nR/M$ of their corresponding
$\pi$ entries.

Call the other types second kind. For a fixed $t>0$ replace
$z_i$ by $z_i/t$ for the second kind only in $F_E(z;X)e^{D(tz;X)}$.
These variables are absent from $F_E$. With $\sigma_i=t$ for
the first kind and $\sigma_i=1$ for the second, the result is
$e^{MA}$, where
\begin{equation}\label{eq:defA}
         MA=\log F_E+D(\sigma z;X),\qquad
         (\sigma z)_i=\sigma_i z_i .
\end{equation}
The coefficient at $\nu$ before this change equals the new coefficient
times $t^{l(\nu)}$, where $l(\nu)$ is the total multiplicity of the
second kind. This scalar is positive and will cancel in ratios.

Take $U=U_I(\sigma z;X)$ in Lemma~\ref{lem:sampling}. We give the
details verifying its hypotheses, uniformly in $E$ and $t$. From
the reserves, \eqref{eq:leadsign} for a singleton, and
\eqref{eq:factor}, we have
\begin{equation}\label{eq:linear}
 A_{e_i}(\pi)\ge
   \min\left\{\frac{p^{n^2}}{2S^{10}},\frac1{2\Lambda}\right\}
        \ge 4/Y,\qquad U_0(\pi)\ge4/Y .
\end{equation}
For the first kind the linear term of $D$ at $\pi$ is nonnegative.
For the second, $d(\{i\})>M/2$ and its linear term is unscaled.

Use $L'=n^3$. Both series have the required degree bounds and
their degree $h$ coefficient sums, including weight two on each
$X$-variable, are at most $Y^{(h+1)/8}$. Indeed
\eqref{eq:lognorm} and \eqref{eq:monotone} bound the unweighted
sum for $D/M$ by $2^n 2n^2\Lambda^h$. For $\log F_E/M$ sum
the single-variable logarithms in \eqref{eq:reserve} to get
$2^n(2^{n^3})^h$ for $h\ge1$. For $U$ use
Corollary~\ref{cor:factor}. The extra weight is at most
$2^{n^3(h+1)}$ and $Y=\Lambda^{16n2^n}$.

For a monomial of degree at most $L'$, the difference between
sampling from $H'$ and evaluating at $\pi$ is bounded by
\[
                  L'(Y^{-6}+2nR/M)+(L')^2/M .
\]
The first term telescopes over the draws with replacement, and
the second bounds the probability of drawing the same individual
twice in a box. Multiplying by the norm bound $Y^{1/4}$ for
the terms in \eqref{eq:linear} gives at most $1/Y$. Thus
$\cL_{H'}(A_{e_i}),\cL_{H'}(U_0)\ge3/Y$.

Choose $\rho=a=Y^{-1}$. We have $L'(R+1)\le M/4$. The weighted
sum in \eqref{eq:hyp} is bounded by
\[
     L'Y^{1/8}\sum_{h\ge1}hY^{-7h/8}\le4L'Y^{-3/4}\le1/16.
\]
The derivative norms are at most $Y/L'$ times this sum and
$\|U\|_\rho\le Y$. Since $\delta=2Y^2R/M$ satisfies
$Y\delta\le 1/(2Y)$, \eqref{eq:hyp} holds. In particular
for $|\nu|\le R$ the coefficients $P_\nu$ in that lemma are
positive, and \eqref{eq:mark} yields
\begin{equation}\label{eq:ratio}
       Y^{-1}\le
        \frac{[z^\nu]\cL_{H'}(U e^{MA})}{P_\nu}
                 \le Y .
\end{equation}
For the upper bound we used $|\cL_{H'}(U_0)|\le Y^{1/8}$.
When no types exist $R=0$ and the only coefficient needed is one.

\subsection{Proof of the differential inequalities}

\begin{proof}[Proof of Lemma~\ref{lem:diff}]
For fixed $E$, a term indexed by $\nu$ in $Q_s$ has
$s=s_E+\sum_i\nu_i u_i$, so $|\nu|\le |s|$. By
\eqref{eq:remove}--\eqref{eq:defA} its value is
$\cL_H(X^{\beta_E})t^{l(\nu)}P_\nu$, proving nonnegativity.
Differentiate \eqref{eq:Q} before making the change of variables.
By \eqref{eq:factor},
\[
 \partial_t e^{D(tz;X)}
  =e^{D(tz;X)}\sum_I g_I t^{|I|-1}z_I U_I(tz;X).
\]
After removing $g_I t^{|I|-1}z_I$, the extra factor becomes
$U_I(\sigma z;X)$ under the change. The same power of $t$ occurs
with and without the factor, so \eqref{eq:ratio} applies.
Summing first over $\nu$ and $E$ contributing to $s-u_I$, then
over $I$, proves \eqref{eq:positive}.

For the speed bound, pair a contribution at $\nu-\one_I$ in
$Q_{s-u_I}$ with the one at $\nu$ in $Q_s$ for the same $E$.
Here $\one_I$ is the multi-index of the types in $I$. By
\eqref{eq:lower},
\[
 t^{|I|+l(\nu-\one_I)}P_{\nu-\one_I}
   \le (2Y|\nu|/M)^{|I|} t^{l(\nu)}P_\nu
   \le (2Y|s|/M)t^{l(\nu)}P_\nu.
\]
The exponent on the left is at least $l(\nu)$, and $2YR/M\le1$.
Use the upper bound in \eqref{eq:positive}, at most $2^n$ sets $I$
and $g_I\le2n^2M$. This gives \eqref{eq:speed}.
Continuity gives the asserted nonnegativity at zero.
\end{proof}

\subsection{Two counting operations on the trivial cover}

We give both operations explicitly because they have different
roles. Inserting a type bounds the price of the correction in
\eqref{eq:restore}. Removing one label at every rare vertex will
cancel a factor $R$ in the relative loss.

For $|s|\le R$,
\begin{equation}\label{eq:insert}
                 W_0(s-u_i)\le (YR/M) W_0(s).
\end{equation}
Indeed start with a legal selection of sizes $s-u_i$ and expose
only the words it reads. There are at least $M-(n+1)R\ge M/2$
sheets with no selected position or exposed word in any component.
Insert the type on one such sheet. It is propagation-closed and
has only one sign. In each component a suitable constant word
suffices, with remaining frequency at least $p-Y^{-6}-nR/M\ge p/2$.
Independence between components gives at least
$M(p/2)^n/2\ge M/Y$ successful insertions on average. Given the
result and the full middle configuration, there are at most $R$
possible sheets on which to undo the insertion. Counting with
the uniform orders of the table gives \eqref{eq:insert}.
Applying this successively to the height decomposition of $r$
gives $W_0(r)\ge1$ since $YR/M\le1$. This holds also at $R=0$.

If there are $q\ge1$ rare vertices, then
\begin{equation}\label{eq:common}
              M^q W_0(r-\one)\ge (R/q)W_0(r).
\end{equation}
Fix the entire middle configuration. Choose once and for all a
rare vertex with largest size. Given a legal selection, choose
any one of its labels at that vertex, at least $R/q$ choices.
Use this as the first label of a common total order, keeping the
others in their natural order. Remove the least element of every
rare set. If $A\subseteq C$ and the removed element of $C$ belongs
to $A$, it is also the least element of $A$. Thus all propagations
survive. Prohibitions and middle requirements can only be relaxed.
The resulting selection and the $q$ removed labels determine the
original selection and the distinguished choice. Count and average
over the middle configurations to obtain \eqref{eq:common}.

\subsection{Finishing the comparison}

\begin{proof}[Proof of Proposition~\ref{prop:rare}]
If $b>0$, monotonicity in \eqref{eq:positive} gives
$W_*(r)\le Q_r(1)$. Expand the correcting exponential at the second
endpoint in \eqref{eq:endpoints} and apply \eqref{eq:insert}
once per chosen type, with repetitions. We get
\[
 e^{-\gamma b}W_*(r)
 \le \exp\bigl(-\gamma b+2^n Kb\,YR/M\bigr) W_0(r)
 \le e^{-\gamma b/2}W_0(r).
\]
Here $2^n K Y R/M\le\gamma/2$ by \eqref{eq:scales} and
\eqref{eq:rare}. Since $1-e^{-\gamma/2}\ge1/(4Y)$ and $d\le n^2M$,
this implies the result.

Suppose $b=0$. As $d>0$, there are $q\ge1$ rare vertices.
Let $J$ consist of all same-sign connected components of the rare
vertices. These are the types in the first layer of $r$ because
each $r_v\ge1$. We have $u_J=\one$ and $g_J=d(J)\ge d$.
In fact a relabelling in the definition of $d(J)$ lifts to a
relabelling constant on each middle component, where all internal
edges are already identities.

For $1-1/(2Y^4 R)\le t\le1$, \eqref{eq:speed} implies
\[
           Q_{r-\one}(t)\ge t^{Y^4R}Q_{r-\one}(1)
                       \ge e^{-1} W_0(r-\one).
\]
This follows by differentiating $t^{-Y^4 R}Q_{r-\one}(t)$.
Also $t^{|J|-1}\ge e^{-1}$ since $|J|\le R$.
Integrate only the $J$ term of the lower bound in
\eqref{eq:positive} on this interval. By \eqref{eq:common},
\[
 \begin{aligned}
 W_0(r)-W_*(r)
   &\ge \frac{d}{16Y^5R} W_0(r-\one)\\
   &\ge \frac{d}{16qY^5 M^q} W_0(r)
    \ge \frac{d}{Y^6 M^f}W_0(r).
 \end{aligned}
\]
This proves the second proposition and completes the proof of the
theorems.
\end{proof}

\section{Scope of the argument}\label{sec:scope}

The two sources of a large threshold are visible in
Lemma~\ref{lem:scale}. At a single separation scale $1/S$, the
estimate $M\ge S^{D_n}$ pays for the size of directed closures,
conditioning on the sizes, and the comparison under sampling.
To handle all profiles we iterate this power bound up to $n+1$
times. The latter cost disappears for profiles whose distinct
normalized inclusion sizes, including the endpoints, are separated
by at least $2^{-n}$. For those profiles it suffices to take
$M\ge 2^{nD_n}$.

The smallness conditions in Lemma~\ref{lem:sampling} already
restrict the degree. Indeed, the terms with $u=e_i$ in the sum
in \eqref{eq:hyp} give $L'\rho a\le1/16$, and $B_1\ge a$ gives
$\delta\le1/2$. Thus
\[
       R/M\le a\rho/4\le 1/(64L').
\]
For $R\ge1$ this even implies $L'(R+1)\le M/32$.

The two positive averages in Section~\ref{sec:applysampling} do not by
themselves guarantee a positive marked coefficient at arbitrary degrees.
For example, take a box with two equally frequent letters and even
total $M$. Let $X$ denote the first letter variable and put $A=zX$
and $U=X-1/4$. Then $\cL(A_1)=1/2$ and $\cL(U_0)=1/4$, whereas
for $0\le j\le M/2$ the ratio of coefficients in \eqref{eq:mark} is
\[
                       \frac{M/2-j}{M-j}-\frac14 .
\]
It is negative for $j>M/3$. In our application the separation into
middle and rare vertices ensures the much smaller bound
$R/M\le n^2Y^{-64}$.

\appendix
\section{The sorting inequality used in the proof}\label{app:sorting}

We give a short proof of the Boolean sorting inequality of Ruozzi
\cite[Theorem~3.8]{R} used in \eqref{eq:pin}.
Let $g$ be nonnegative and log-supermodular on arrays of $s$ rows
and $k$ binary columns. Let $f_i$ be nonnegative functions of one
row and suppose $g(x)\le\prod_i f_i(z_i(x))$ with the column ordering
of Section~\ref{sec:tilt}. We prove
\begin{equation}\label{eq:sorting}
                    \sum_x g(x)\le\prod_i\sum_y f_i(y).
\end{equation}

First, log-supermodularity is preserved by summing out one bit.
Write $g_i(x)=g(x,i)$, $u=x\wedge y$, $v=x\vee y$. The same-bit
products are bounded by $g_i(u)g_i(v)$. Each cross product
$c=g_0(x)g_1(y)$, $d=g_1(x)g_0(y)$ is at most
$A=g_0(u)g_1(v)$, and $cd\le A g_1(u)g_0(v)$ by the same-bit
bounds. Thus $c+d\le A+g_1(u)g_0(v)$ by $(A-c)(A-d)\ge0$ if
$A>0$, and directly otherwise. Summing proves the assertion.

We also use a finite product comparison. For decreasing nonnegative
lists $(a_i),(b_i)$ of equal length, if every prefix product of
the first is bounded by the corresponding prefix product of the
second, then $\sum a_i\le\sum b_i$. For $t>0$ take the prefix
where $a_i>t$. The product bounds imply
$\sum_{a_i>t}\log(a_i/t)\le\sum_{b_i>t}\log(b_i/t)$.
Integrate from $0$ to $\infty$ using $\int_0^a\log(a/t)\,dt=a$.

For one column identify a vector with its set $U$ of ones and write
$w(U)=\prod_{i\in U}f_i(1)\prod_{i\notin U}f_i(0)$.
Then $g(U)\le w([|U|])$. Fix a size $l$ and any $j$ distinct
$l$-sets $U_1,\ldots,U_j$. Sort these $j$ sets by repeated
comparators $(A,B)\mapsto(A\cup B,A\cap B)$ in a fixed sorting
network, for instance adjacent comparisons in bubble sort.
Each comparator weakly increases the product of the $g$-values.
The outputs are $Z_r=\{i:m_i\ge r\}$, where $m_i$ counts occurrences
of $i$ among the $j$ inputs. Thus
\[
        \prod_r g(U_r)\le\prod_r g(Z_r)
                 \le\prod_r w([|Z_r|])=\prod_r w(\sigma U_r),
\]
where $\sigma$ is any common permutation ordering the multiplicities
decreasingly. The last identity follows by counting occurrences
at each coordinate. The sets $\sigma U_r$ are still distinct
$l$-sets. Taking the $j$ largest $g$-values gives the prefix product
comparison with the decreasing list of $w$-values at size $l$.
The preceding paragraph gives the sum comparison at this size.
Sum over $l$ to obtain \eqref{eq:sorting} for one column.

Finally fix the first $k-1$ columns. Apply the one-column assertion
to the last column, using the previously sorted row prefixes as
the fixed inputs to the $f_i$. This gives the same pointwise
hypothesis on $k-1$ columns for the marginal of $g$ and the
functions $f_i(y,0)+f_i(y,1)$. The marginal is log-supermodular
by the first paragraph. Induction completes the proof.


\begin{thebibliography}{9}
\raggedright

\bibitem{C}
P.~Csikv\'ari,
\emph{Extremal regular graphs: the case of the infinite regular tree},
\arxiv{1612.01295v2}~(2017).

\bibitem{R}
N.~Ruozzi,
\emph{The Bethe partition function of log-supermodular graphical models},
Advances in Neural Information Processing Systems \textbf{25}
(2012), 117--125. \arxiv{1202.6035v2}.
Theorem numbers refer to this arXiv version.

\bibitem{W}
Y.~Watanabe,
\emph{A conjecture on independent sets and graph covers},
\arxiv{1109.2445v3}~(2011).

\bibitem{WR}
Y.~Watanabe,
\emph{Coefficientwise extremality and rigidity for independent sets in
bipartite graph covers},
\arxiv{2610.14892}~(2026).

\end{thebibliography}
\end{document}